\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\title{The best way to search two boxes: a proof of a conjecture of Bui, Lidbetter and Lin}
\author{Vamshi Jandhyala}
\date{29 November 2026\\[2pt] \small Preprint v1, \href{https://doi.org/10.5281/zenodo.24661870}{doi:10.5281/zenodo.24661870}; \texttt{github.com/jvvk/mathematics}, tag \texttt{pure-search-two-boxes-v1}}

\begin{document}
\maketitle

\begin{abstract}
An object is hidden in one of two boxes. Each look into the right box finds it with probability $q=(m-1)/m$, each
look takes one unit of time, and the searcher must fix the whole order of looks in advance. Bui, Lidbetter and Lin
conjectured that the order minimising the worst-case expected search time is $1,2$ followed by $m-1$ looks at box~2
and $m-1$ looks at box~1, repeated forever, and they gave computational evidence for $m=3$. We prove the conjecture
for every $m\ge3$, show that this order and its mirror image are the only best ones, and find the value
$2+\frac1{m-1}+\frac{m-1}{m^m-m}$. The proof is a budget argument: after the first two looks each box has a fixed
budget for its remaining expected time; measured in the current period, every departure from the pattern costs one
of the boxes at least $m^{2-m}$, and the slack in each budget is less than that.
\end{abstract}

\section{A search to try first}

A coin is hidden in one of two boxes, and you do not know which. Each time you look into the box that holds it you
find it with probability $2/3$; with probability $1/3$ you overlook it. Every look takes a minute. You must write down
the full order of your looks in advance, and you will be judged by your expected search time in the worse of the two
cases (coin in box~1 or coin in box~2). What order would you write?

Alternating $1,2,1,2,\dots$ is natural, but it favours box~1: the expected time is $2$ minutes if the coin is in box~1
and $3$ if it is in box~2. The order $1,2,2,1,2,1,\dots$ (alternating after the first two looks) does better, with
worst case $8/3$. Bui, Lidbetter and Lin \cite{BLL} found the order
\[
1,\ 2,\ (2,\ 2,\ 1,\ 1)\ \text{repeated},
\]
whose expected time is $31/12\approx2.583$ minutes wherever the coin is, conjectured that it is the best, and reported
that every order with worst case at most $31/12$ begins with $1,2$ followed by fifteen copies of $2,2,1,1$ (or the same
with the boxes swapped). They extended the conjecture to every detection probability $q=(m-1)/m$
\cite[Conjecture~21]{BLL}. For $m=2$ the order $1,2,(2,1)$ was already known to be optimal \cite{BLL,Ruckle}. This note
proves the conjecture for every $m\ge3$.

\section{The game and the result}

There are two boxes; the searcher looks into one box per unit of time, and a look into the box holding the object
finds it with probability $q=1-r$, independently of earlier looks. Here $r=1/m$ is the overlook probability, $m\ge3$
an integer. A pure strategy is an infinite sequence $\xi\in\{1,2\}^{\mathbb N}$ of boxes. Write $n_i(s)$ for the number
of looks into box~$i$ among the first $s$ terms of $\xi$. If the object is in box~$i$, the probability that it has not
been found after $s$ looks is $r^{n_i(s)}$, so the expected search time is
\begin{equation}\label{eq:u}
u_i(\xi)=\sum_{s\ge0}\Pr(\text{search lasts more than }s)=\sum_{s\ge0}r^{\,n_i(s)} .
\end{equation}
Each look at box~$i$ multiplies all later terms of $u_i$ by $r$. A best pure strategy minimises
$\max\{u_1(\xi),u_2(\xi)\}$. (The searcher in \cite{BLL} plays a zero-sum game against a hider; for $q>1/2$ the
searcher has no optimal pure strategy, and the question is the best deterministic order.)

\begin{theorem}\label{thm:main}
Let $m\ge3$ and $r=1/m$. The minimum of $\max\{u_1(\xi),u_2(\xi)\}$ over all pure strategies is
\[
V_m=2+\frac1{m-1}+\frac{m-1}{m^m-m}\ \Bigl(=2+\frac1m+\frac{m^{m-2}+m-2}{(m-1)(m^{m-1}-1)}\Bigr).
\]
It is attained by $\xi^*=1,2,(2^{m-1},1^{m-1})$ repeated, for which $u_1=u_2=V_m$, and by its mirror image
$2,1,(1^{m-1},2^{m-1})$ repeated, and by no other sequence.
\end{theorem}

The second form of $V_m$ is the one printed in \cite{BLL}; the two agree by direct algebra. For $m=3$, $V_3=31/12$.

\section{Budgets}

Everything rests on one observation about the sums \eqref{eq:u}.

\begin{lemma}[tail bound]\label{lem:tail}
For every sequence and every $s_0\ge0$, $\displaystyle\sum_{s\ge s_0}r^{n_i(s)}\ge\frac{r^{\,n_i(s_0)}}{1-r}$,
with equality exactly when every look from position $s_0$ on is at box~$i$.
\end{lemma}

\begin{proof}
The count rises by at most one per look, so $n_i(s_0+t)\le n_i(s_0)+t$ and $r^{n_i(s_0+t)}\ge r^{n_i(s_0)}r^t$.
\end{proof}

Now fix the repeating block $\tau^*=(2^{m-1},1^{m-1})$ repeated, and for a sequence $\sigma$ write
$X(\sigma)=\sum_sr^{n_1(s)}$ and $Y(\sigma)=\sum_sr^{n_2(s)}$ (the same sums as $u_1,u_2$; the new letters mark that
$\sigma$ will be the tail of a longer sequence). Put
\[
\rho=r^{m-1},\qquad \delta=\frac{(m-1)\rho}{1-\rho},\qquad Z_1=m+\frac r{1-r}+\delta,\qquad Z_2=\frac1{1-r}+\delta .
\]
Read $Z_1$ and $Z_2$ as budgets. Their main terms are what Lemma~\ref{lem:tail} forces on any sequence that starts
with $m-1$ looks at box~2 and then looks at box~1 forever (for $X$), or that looks at box~2 forever (for $Y$); $\delta$,
the same for both, is the slack. Figure~\ref{fig:budget} shows the pattern and the two ways of leaving it.

\begin{lemma}\label{lem:Z}
$X(\tau^*)=Z_1$ and $Y(\tau^*)=Z_2$.
\end{lemma}

\begin{proof}
A period of $\tau^*$ has length $2m-2$. Over positions $s=0,\dots,2m-3$ the box-1 terms are $1$ ($m$ times, for
$s\le m-1$) and then $r,r^2,\dots,r^{m-2}$; the box-2 terms are $1,r,\dots,r^{m-1}$ and then $r^{m-1}$ ($m-2$ more
times). After one period both counts have risen by $m-1$, so the rest of each sum is $\rho$ times the whole. Hence
\[
X(\tau^*)=\frac{m+\frac{r-\rho}{1-r}}{1-\rho},\qquad Y(\tau^*)=\frac{\frac{1-\rho}{1-r}+(m-1)\rho}{1-\rho},
\]
and these simplify to $Z_1$ and $Z_2$ (for $X$, note $m+\frac{r-1}{1-r}=m-1$).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.8cm,y=0.8cm]
\tikzset{b1/.style={draw,fill=blue!22},b2/.style={draw,fill=orange!35}}
\foreach \x in {0,1,2} {\path[b2] (\x,0) rectangle ++(1,1); \node at (\x+0.5,0.5) {\small 2};}
\foreach \x in {3,4,5} {\path[b1] (\x,0) rectangle ++(1,1); \node at (\x+0.5,0.5) {\small 1};}
\foreach \x in {6,7,8} {\path[b2] (\x,0) rectangle ++(1,1); \node at (\x+0.5,0.5) {\small 2};}
\foreach \x in {9,10,11} {\path[b1] (\x,0) rectangle ++(1,1); \node at (\x+0.5,0.5) {\small 1};}
\node at (12.8,0.5) {$\cdots$};
\draw[decorate,decoration={brace,amplitude=4pt}] (0,1.15) -- (6,1.15) node[midway,above=4pt] {\small one period of $\tau^*$};
\draw[decorate,decoration={brace,amplitude=4pt}] (6,1.15) -- (12,1.15) node[midway,above=4pt] {\small same problem, scaled by $\rho$};
\draw[->,thick] (1.5,-0.2) -- (1.5,-1.0) node[anchor=north east,xshift=16pt,align=center] {\small (a) a 1 here:\\ \small $Y\ge Z_2-\delta+r^{\,j}$};
\draw[->,thick] (4.5,-0.2) -- (4.5,-1.0) node[anchor=north west,xshift=-16pt,align=center] {\small (b) a 2 here:\\ \small $X\ge Z_1-\delta+r^{\,k}$};
\node[align=left,anchor=west] at (8.4,-1.65) {\small each deviation costs $\ge r^{m-2}=m\rho$,\\ \small but the slack is $\delta=\frac{(m-1)\rho}{1-\rho}<m\rho$};
\end{tikzpicture}
\caption{The tail $\tau^*$ for $m=4$ (two periods). A look at box~1 among the first $m-1$ positions, at position
$j\le m-2$, pushes $Y$ over its budget; a look at box~2 among the next $m-1$ positions, after $k\le m-2$ looks at
box~1, pushes $X$ over its budget. Following the period exactly leaves the same problem, scaled by $\rho=r^{m-1}$.}
\label{fig:budget}
\end{figure}

\begin{lemma}[budget lemma]\label{lem:budget}
$\tau^*$ is the only sequence $\sigma$ with $X(\sigma)\le Z_1$ and $Y(\sigma)\le Z_2$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:Z}, $\tau^*$ meets both budgets. Let $\sigma$ meet both. We show that $\sigma$ begins with one period
of $\tau^*$; there are two ways to fail.

(a) \emph{Box 1 too early.} Suppose the first look at box~1 is at position $j\le m-2$ (positions are counted from
$0$). Then $n_2(s)=s$ for $s\le j$, and $n_2(j+1)=j$. By Lemma~\ref{lem:tail} applied at $s_0=j+1$,
\[
Y(\sigma)\ge\sum_{s=0}^{j}r^s+\frac{r^j}{1-r}=\frac1{1-r}+r^j .
\]

(b) \emph{Box 2 too early.} Suppose the first $m-1$ looks are at box~2 but some look among positions
$m-1,\dots,2m-3$ is at box~2; let it be the first such, at position $m-1+k$ with $0\le k\le m-2$, so that it follows
exactly $k$ looks at box~1. (The case $k=0$ includes every sequence that starts with $m$ or more looks at box~2.) The
box-1 terms are $1$ for $s\le m-1$, then $r,\dots,r^k$, and $n_1(m+k)=k$. By Lemma~\ref{lem:tail} at $s_0=m+k$,
\[
X(\sigma)\ge m+\frac{r-r^{k+1}}{1-r}+\frac{r^k}{1-r}=m+\frac r{1-r}+r^k .
\]

In both cases the excess over the main term of the budget is at least $r^{m-2}=m\rho$, while the slack is
$\delta=(m-1)\rho/(1-\rho)$. Now $m\rho>\delta$ is equivalent to $m(1-\rho)>m-1$, that is, to $m\rho=r^{m-2}<1$, which
holds because $m\ge3$. So (a) gives $Y(\sigma)>Z_2$ and (b) gives $X(\sigma)>Z_1$, and $\sigma$ begins with
$2^{m-1}1^{m-1}$.

After this period both counts equal $m-1$, so the remaining sums are $\rho X(\sigma')$ and $\rho Y(\sigma')$, where
$\sigma'$ is the rest of $\sigma$. The parts already spent are the period sums of $\tau^*$, which by the proof of
Lemma~\ref{lem:Z} are $(1-\rho)Z_1$ and $(1-\rho)Z_2$. So $\sigma'$ again satisfies $X(\sigma')\le Z_1$ and
$Y(\sigma')\le Z_2$, and the argument repeats. By induction $\sigma$ agrees with $\tau^*$ on every period.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

Swap the labels if necessary so that the first look is at box~1. If the second look is also at box~1, then
$n_2(s)=0$ for $s\le2$ and $u_2\ge3$. But $V_m<3$, since $\frac1{m-1}\le\frac12$ and $\frac{m-1}{m^m-m}<\frac12$. So a
sequence with $\max\{u_1,u_2\}\le V_m$ begins $1,2$. Writing $\sigma$ for the rest, \eqref{eq:u} gives
\[
u_1=1+r+rX(\sigma),\qquad u_2=2+rY(\sigma).
\]
By Lemma~\ref{lem:Z} and $Z_1-Z_2=m-1$,
\[
1+r+rZ_1=2+rZ_2=2+\frac r{1-r}+r\delta=2+\frac1{m-1}+\frac{m-1}{m^m-m}=V_m ,
\]
using $r\rho/(1-\rho)=1/(m^m-m)$. So $\max\{u_1,u_2\}\le V_m$ holds exactly when $X(\sigma)\le Z_1$ and
$Y(\sigma)\le Z_2$, that is, by Lemma~\ref{lem:budget}, exactly when $\sigma=\tau^*$. Then $u_1=u_2=V_m$.

This settles everything. $\xi^*$ attains $V_m$. A sequence with worst case below $V_m$ would in particular have worst
case at most $V_m$, so it would be $\xi^*$ or its mirror, whose worst case is $V_m$; so none exists. And any sequence
attaining $V_m$ is $\xi^*$ or its mirror. \qed

\section{Remarks}

The whole proof is the comparison $m\rho>\delta$: the cheapest way to leave the pattern costs one box $r^{m-2}$, and
the slack in each budget is $(m-1)r^{m-1}/(1-r^{m-1})$, both measured in the rescaled tail. After $k$ correct periods
the cost of a deviation and the slack both carry the factor $\rho^k$ (and the factor $r$ from the opening looks), so
there is no uniform gap between the best value and that of every other order: for $m=3$ the order
$1,2,(2,2,1,1)^k,1,(2,2,1,1)^\infty$ exceeds $31/12$ by only $3^{-(2k+1)}$. Each deviation is ruled out by one box's sum alone, so no
mixture of the two boxes' times is needed. For $m=2$ the two quantities are equal ($r^{0}=1=\delta$), which is why that
case looks different; there the optimality of $1,2,(2,1)$ follows from the game-theoretic analysis in
\cite{BLL,Ruckle}.

The margin is thin. In the budget of Lemma~\ref{lem:budget} the cheapest deviation exceeds the slack by
$m\rho-\delta=\rho\,\frac{1-m\rho}{1-\rho}$, which after the first two looks is worth $r(m\rho-\delta)$ minutes: about
$1/36\approx0.028$ for $m=3$ and about $10^{-10}$ for $m=10$. This is why floating-point searches for the best order become
unreliable as $m$ grows, and why an exact argument is needed.

\section*{Verification and AI use}

The accompanying archive contains an exact rational check of every identity and inequality above for
$m=3,\dots,120$, an exhaustive search over all prefixes of length $4m$ for $m=3,\dots,6$ (only $\xi^*$ and its mirror
survive the bounds of Lemma~\ref{lem:tail}), and an independent check written separately. The budget lemma and the
theorem are formalised in Lean~4 with Mathlib for every $m\ge3$ (\texttt{lean/}). The proof was found by Claude
(Anthropic), which also wrote the Lean formalisation; Codex (OpenAI) checked it independently. The author takes
responsibility for the content.

\end{document}